\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\usepackage[margin=1in,headheight=15pt]{geometry}
\definecolor{blueink}{HTML}{154C61}
\usepackage[colorlinks=true,allcolors=blueink]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\OO}{\mathcal O}
\newcommand{\Mov}{\overline{\mathrm{Mov}}}\newcommand{\Eff}{\overline{\mathrm{Eff}}}\newcommand{\Nef}{\mathrm{Nef}}
\newcommand{\U}{\mathcal U}\newcommand{\cC}{\mathcal C}\newcommand{\dra}{\dashrightarrow}
\DeclareMathOperator{\intr}{int}
\title{\color{blueink}\bfseries Holomorphic curves in interior black-hole\\ charge directions of a Calabi--Yau threefold}
\author{Christopher D. Long}
\date{27 December 2026}
\hypersetup{pdftitle={Holomorphic curves in interior black-hole charge directions of a Calabi-Yau threefold},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Alim, Heidenreich and Rudelius asked whether every integral charge $q$ in the dual of the effective divisor cone of a Calabi--Yau threefold $X$ has a positive multiple represented by a holomorphic curve. We prove that for every interior charge there is an integer $N\ge1$ such that every positive multiple of $Nq$ is represented by a smooth connected curve on $X$. The curves are complete intersections on a model obtained by flops and move in families whose images contain a dense open subset of $X$. One $N$ works on any closed cone whose nonzero classes are interior. On such a cone the genera can be bounded quadratically in ample degree. If $X$ is a Mori dream space, one index works on the entire dual cone, including its boundary, for effective one-cycles with connected support. In a toric hypersurface example we construct such cycles with index one. These results do not establish nonvanishing of a BPS index.
\end{abstract}

\section{Statements}

Let $X$ be a smooth projective Calabi--Yau threefold over $\C$ with $K_X=0$ and $h^1(\OO_X)=0$. By Serre duality $h^2(\OO_X)=0$, so divisor classes span $H^2(X,\R)$. Let $\Eff\subset H^2(X,\R)$ be the closed cone of effective divisors, $\Mov$ the closed movable cone, and
\[
 \cC=\{q\in H_2(X,\R):\ q\cdot E\ge0\ \text{for all }E\in\Eff\}.
\]
Write $\Lambda=H_2(X,\Z)/\mathrm{tors}$ and let $\tau$ be the exponent of the torsion subgroup, with $\tau=1$ if it is trivial. We use the same symbol for an integral charge and its real image. Throughout, a nonzero charge has nonzero real image. A nonempty effective curve has positive ample degree and cannot represent a torsion class.

In M-theory on $X$, wrapping an M2-brane on a holomorphic curve gives a classical BPS configuration. The proposed agreement of the BPS and black-hole extremality bounds on $\cC$ motivated two geometric conjectures of Alim, Heidenreich and Rudelius \cite[\S6]{ahr}.
\begin{itemize}
\item \emph{Tower version.} For each nonzero $q\in H_2(X,\Z)$ with real image in $\cC$ there is a holomorphic curve in the class $kq$ for some $k\ge1$.
\item \emph{Sublattice version.} One $k$ works for all such $q$.
\end{itemize}
They and Gendler et al.\ \cite{ghmmr} tested these conjectures up to finite degree by computing Gopakumar--Vafa invariants. In the two-derivative theory the interior of $\cC$ describes the charges of static spherical BPS flows of the chosen orientation that stay inside the extended K\"ahler cone up to a regular horizon \cite{f12}. Our proofs use only the geometry of the cone.

\begin{theorem}\label{tower}
Let $q\in H_2(X,\Z)$ have its real class in $\intr\cC$. There is an integer $N\ge1$ such that for every $m\ge1$ the class $mNq$ contains a smooth connected curve $C_m\subset X$. Each $C_m$ moves in a family whose union contains a dense open subset of $X$, and its normal bundle is a sum of two line bundles of positive degree.
\end{theorem}

The index in this result can be chosen uniformly away from the boundary.

\begin{theorem}\label{sub}
\begin{enumerate}
\item[(a)] Let $K$ be a closed cone with $K\setminus\{0\}\subset\intr\cC$. There is one $N\ge1$ for which all the conclusions of Theorem~\ref{tower} hold for every integral charge with nonzero real image in $K$.
\item[(b)] If $X$ is a Mori dream space, there is a $k\ge1$ such that for every integral charge $q$ with nonzero real image in $\cC$, the class $kq$ is represented by an effective one-cycle with connected support.
\end{enumerate}
\end{theorem}

Part (b) gives the sublattice statement on the whole cone when one allows reducible cycles and multiplicities. It gives no assertion of irreducibility on the boundary. For general $X$ both the boundary and uniformity as one approaches it remain open.

\section{Smooth curves on every interior ray}

Let $\U=\intr\Mov$. We identify divisor spaces by strict transform and curve spaces by duality. By Kawamata \cite[Theorems 1.9, 2.3 and 2.6]{kaw} every $D\in\U$ is big and is nef on some model $X_i$ obtained from $X$ by flops. A sufficiently small neighbourhood in $\U$ meets only finitely many nef chambers. They all contain $D$ and are given there by finitely many rational linear inequalities. We use two facts proved in \cite[Theorem 1, Proposition 2]{f12}. The first is a case of a theorem of Lehmann and Xiao \cite[Theorem 1.8]{lx}.
\begin{itemize}
\item[(i)] The map $\U\to\intr\cC$, $D\mapsto D^2$, is a homeomorphism, where $D^2$ is computed on any $X_i$ on which $D$ is nef.
\item[(ii)] For $D\in\U$ the linear map $D\,\cdot:H^2(X,\R)\to H_2(X,\R)$, computed on such an $X_i$, does not depend on $X_i$ and is invertible.
\end{itemize}

\begin{lemma}\label{factor}
For each $q_0\in\intr\cC$ there is a rational $A\in\U$ such that, for all $q$ in a neighbourhood of $q_0$, the class $B(q)=(A\cdot)^{-1}q$ lies in $\U$ and is nef together with $A$ on some $X_k$. In particular, rational $q$ there admit a factorization $A\cdot B(q)=q$ with both factors rational.
\end{lemma}
\begin{proof}
By (i), $q_0=L^2$ for $L\in\U$. Take a neighbourhood $W$ of $L$ as above. In every chamber meeting $W$ impose as equalities all its defining inequalities that are equalities at $L$. Together these equations define a rational subspace containing $L$. All remaining inequalities are strict near $L$. Thus we can take rational $A$ arbitrarily close to $L$ in the subspace, nef on every model whose chamber meets $W$.

On any one of these models multiplication by $A$ tends to multiplication by $L$. By (ii) the inverses converge as well, so $(A\cdot)^{-1}q_0\to L$. Fix such an $A$ with $B(q_0)\in W$. The linear map $B$ has rational coefficients, and $B(q)\in W$ for all $q$ close enough to $q_0$. Any chamber containing $B(q)$ contains $A$, and (ii) ensures that $A\cdot B(q)=q$ on that model.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tower}]
Take $A,B=B(q)$ and $X_k$ from Lemma~\ref{factor}. Both classes are nef and big on the smooth model $X_k$, and $K_{X_k}=0$. By the base-point-free theorem \cite[Theorem 3.3]{km} there is an $n\ge1$ such that $nA$ and $nB$ are classes of globally generated line bundles. Fix these bundles. Since $(nA)^3>0$, the image of the system $|nA|$ has dimension three. A general member $S$ is a smooth irreducible surface by Bertini's theorem.

Identify the common open set $V$ of $X_k$ and $X$ on which the flop sequence is an isomorphism. Both complements have dimension at most one. The general $S$ contains no curve component of $X_k\setminus V$, so $S\setminus V$ is finite. For any $j\ge1$ take a general $T_j\in|jnB|$. It misses this finite set. The restricted system on $S$ is base-point-free and has self-intersection
\[
 j^2n^3 A\cdot B^2=j^2n^3 q\cdot B>0
\]
since $q\in\intr\cC$ and $B\in\Eff\setminus\{0\}$. Its image has dimension two. Bertini now gives a smooth irreducible curve $Z_j=S\cap T_j$ contained in $V$. Thus $Z_j$ is a complete intersection on $X_k$ and a smooth projective curve on $X$. The strict transforms of the two divisors on $X$ could share extra curves outside $V$.

Pairing with divisors gives the real class $jn^2q$ on $X$. To recover the integral class, keep $S$ fixed. On $S$ we have $[Z_j]=j[Z_1]$ integrally, since the defining line bundles are tensor powers. Removing finitely many points from $S$ preserves $H_2$ with integral coefficients. Indeed, by excision the relative groups in degrees two and three are sums of the corresponding groups of $(\R^4,\R^4\setminus\{0\})$, which vanish. Thus the equality holds in $H_2(S\cap V,\Z)$ and hence in $H_2(X,\Z)$. As $[Z_1]-n^2q$ is torsion, we obtain
\[
 [Z_{m\tau}]=m\tau n^2 q\quad\text{in }H_2(X,\Z).
\]
Set $N=\tau n^2$ and $C_m=Z_{m\tau}$.

For each $j$, vary both $S$ and $T_j$. The incidence of a point and a pair of divisors containing it is a product of projective bundles over $X_k$ because the systems are base-point-free. It is irreducible, so restricting to the nonempty open set of good pairs still gives a dominant family. Its image contains a dense open subset of $X$. The integral class is constant in this smooth proper family over a connected parameter space. On $V$ the normal bundle is $\OO(S)|_{Z_j}\oplus\OO(T_j)|_{Z_j}$. The degrees have the signs of $A\cdot q$ and $B\cdot q$, both positive.
\end{proof}

\section{A uniform index}

\begin{proof}[Proof of Theorem~\ref{sub}(a)]
Take an integral ample class $H$. It lies in the interior of $\Eff$, so $H\cdot q$ is strictly positive on the compact unit slice of $\cC$. Thus the slice
\[
 \Sigma=\{q\in K:H\cdot q=1\}
\]
is compact. We may assume it is nonempty. For each $q_0\in\Sigma$ use Lemma~\ref{factor} and keep $A$ fixed. Choose a small closed rational polytope $P$ in the rational hyperplane $H\cdot q=1$, containing $q_0$ in its relative interior there, such that $P\subset\intr\cC$ and $B(P)\subset W$. Here $W$ is the neighbourhood in the proof of the lemma. A finite collection of these polytopes covers $\Sigma$.

For each chosen $P$ and each chamber meeting its $W$, form the cone
\[
 \sigma=\R_{\ge0}\bigl(P\cap B^{-1}(\Nef(X_k))\bigr)
\]
when the intersection is nonempty. This cone is rational polyhedral since $B$ is rational linear and the chamber has finitely many rational defining inequalities on $W$. These finitely many cones cover $K$. On each cone we have one fixed model $X_k$ and one rational $A$. For every nonzero $q$ in it, $A$ and $B(q)$ are big and nef on that model and $A\cdot B(q)=q$, by homogeneity.

By Gordan's lemma the monoid $\sigma\cap\Lambda$ has finitely many nonzero generators $u_1,\ldots,u_s$. By the base-point-free theorem, a common multiple $n$ makes $nA$ and every $nB(u_i)$ classes of globally generated line bundles on the chosen model. Take a common multiple over all the cones. If $q=\sum_i a_i u_i$ in $\Lambda$ with $a_i\in\Z_{\ge0}$, tensoring the corresponding bundles to powers $a_i$ gives a globally generated bundle of class $nB(q)$. The construction in Theorem~\ref{tower} now works with this same $n$ for every nonzero integral charge in $K$. Its torsion calculation applies to every lift of $q$, so $N=\tau n^2$ suffices.
\end{proof}

\begin{corollary}[Genus bound]
For the fixed $H,K,N$ above one may require
$g(C_m)-1\le C_{K,H} (mN H\cdot q)^2$ for all the curves of Theorem~\ref{sub}(a).
\end{corollary}
\begin{proof}
On the chosen model adjunction gives
\[
 2g(C_m)-2=n^3 j\bigl(A\cdot q+j B(q)\cdot q\bigr),\qquad j=m\tau .
\]
The linear and quadratic forms on the right are bounded on the respective compact unit slices. There are only finitely many choices of model and factors, and $H\cdot q$ is a positive integer. Homogeneity proves the bound.
\end{proof}

\begin{lemma}\label{mds}
If $X$ is a Mori dream space, $\cC$ is rational polyhedral and each extremal ray is spanned by an irreducible curve that moves in a family dominating $X$.
\end{lemma}
\begin{proof}
$\Eff$ is rational polyhedral \cite{hk}, and so is $\cC$. Let $R$ be an extremal ray of $\cC$, let $F=\Eff\cap R^\perp$ be the corresponding facet, and let $e$ be a rational class in its relative interior. By \cite[Proposition 1.11]{hk} there are a birational map $g:X\dra X'$ to a normal projective variety, whose inverse contracts no divisor, and a decomposition $e=g^*P+E$ with $P$ semiample on $X'$ and $E\ge0$ supported on the divisors contracted by $g$. Since $e$ is on the boundary of $\Eff$, it is not big. Thus $P$ cannot be big, as its sections in sufficiently divisible degrees pull back to sections for $e$.

Take the connected-fibre map $\psi:X'\to Z$ in the Stein factorization of the morphism defined by a sufficiently divisible multiple of $P$. Then $\dim Z\le2$. The field of rational functions of $Z$ is algebraically closed in that of $X'$. In characteristic zero the generic fibre is therefore geometrically integral, and a general fibre $G$ is integral.

The map $g$ identifies open sets $V\subset X$ and $V'\subset X'$ with $\dim(X'\setminus V')\le1$ and $V$ disjoint from the exceptional divisors of $g$. If $\dim G=1$, the image of $X'\setminus V'$ cannot dominate the surface $Z$, so take $\Gamma=G\subset V'$. Otherwise $G\setminus V'$ has codimension at least two in $G$. Cut $G$ by $\dim G-1$ general very ample divisors from $X'$. The resulting curve $\Gamma$ is irreducible by Bertini and misses $X'\setminus V'$.

Varying the fibre and the hyperplane sections gives a family dominating $X'$ and hence $X$. After restricting to a dense open parameter set we have a flat family of curves in $V$ of constant class. A general member is contained in no given prime divisor, so $\Gamma\in\cC$. Also $\Gamma\cdot e=0$ because $P$ has degree zero on the fibre and $\Gamma$ misses the support of $E$. A nonnegative linear functional on $F$ vanishing at a relative interior point vanishes on $F$. Hence $[\Gamma]$ spans $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sub}(b)]
Choose one family from Lemma~\ref{mds} for each extremal ray. Their images contain dense open subsets of $X$. Since there are finitely many rays, we may choose a common point $x$ in these open sets and one member $\Gamma_i$ through $x$ on each ray.

For each linearly independent subset of the $[\Gamma_i]$ in $\Lambda$, take the index of its integral span in the saturation of that span. Let $k_0$ be a common multiple of these finitely many indices. Every nonzero $q\in\cC\cap\Lambda$ is a nonnegative combination of a linearly independent subset by the conical form of Carath\'eodory's theorem. Since $q$ lies in the saturation, $k_0q=\sum_i a_i[\Gamma_i]$ in $\Lambda$ with nonnegative integers $a_i$. For every integral lift of $q$, the cycle $\sum_i\tau a_i\Gamma_i$ represents $\tau k_0q$ in $H_2(X,\Z)$. Its support is connected because every component passes through $x$. Take $k=\tau k_0$.
\end{proof}

\section{An index-one example for connected cycles}

Consider the hypersurface of \cite[App.\ C.2]{ghmmr}. Its ambient fourfold in the positive chamber of the charge matrix \cite[Eq.~(C.5)]{ghmmr} is
\[
 Y=\mathbb P_{\rm quot}(E)\longrightarrow\mathbb P^2,\qquad
 E=\OO^{\oplus2}\oplus\OO(2).
\]
Here $\mathbb P_{\rm quot}$ parametrizes one-dimensional quotients. Write $h$ for the pullback of the hyperplane class and $\xi$ for the tautological quotient class. Indeed, the coordinates $x_2,x_3,x_6$ have class $h$ and give the base, $x_1,x_4$ have class $\xi$ and $x_5$ has class $\xi-2h$. The positive chamber requires both the base triple and the fibre triple to be nonzero. The anticanonical class is $h+3\xi$. It is very ample since global generation of $E$ embeds $Y$ over the base into a product of projective spaces, with $h+3\xi$ the restriction of $\OO(1,3)$. For any smooth anticanonical member $X$, Lefschetz and the projective bundle formula therefore give
\[
 H_2(X,\Z)\simeq H_2(Y,\Z)\simeq\Z^2,\qquad q\longmapsto (h\cdot q,\xi\cdot q).
\]

We claim that $X$ contains two intersecting lines of degrees $(0,1)$ and $(1,0)$. For the first, let $Z=\mathbb P_{\rm sub}(E)$ parametrize one-dimensional subspaces of the fibres, with universal subline $U$ and rank-two quotient $Q=E/U$ (pullbacks understood). The projective line of quotients of $Q$ is a line in the corresponding plane fibre of $Y$. Restricting the equation of $X$ to these lines gives a section of $\operatorname{Sym}^3 Q\otimes\OO(h)$ on $Z$. Its zeros are exactly the lines contained in $X$.

Put $x=-c_1(U)$ and $c_i=c_i(Q)$. Then $c_1=2h+x$, $c_2=x(2h+x)$, $h^3=0$, $x^3=-2hx^2$ and $\int_Z h^2x^2=1$. Pairing the four Chern roots of the twisted symmetric cube gives
\begin{align*}
 c_4(\operatorname{Sym}^3 Q\otimes\OO(h))
 &=(h^2+3hc_1+9c_2)(h^2+3hc_1+2c_1^2+c_2)\\
 &=429h^2x^2+180hx^3+27x^4=177h^2x^2.
\end{align*}
The nonzero top Chern number forces a zero of the section, giving a line $F$ of degree $(0,1)$. The value $177$ agrees numerically with entry $(0,1)$ of \cite[Table~3]{ghmmr}. We use this agreement only as a check and make no identification of enumerative multiplicities.

The line $F$ meets the line $x_5=0$ in its plane fibre. Choose a point of intersection. In the divisor $\{x_5=0\}\simeq\mathbb P^2\times\mathbb P^1$, fix the $\mathbb P^1$ coordinate of this point. The restriction of $X$ to the resulting plane is linear and vanishes at the chosen point. Thus the plane contains a line $L\subset X$ of degree $(1,0)$ through that point, even if the restriction vanishes identically. Consequently $q_1 L+q_2 F$ is an effective cycle with connected support for every nonzero integral pair in the first quadrant. This includes the entire dual cone because $h$ and $\xi$ are effective. The assertion permits multiplicities and reducible support.

\section{Scope}

\paragraph{Curves and states.} Theorems~\ref{tower} and~\ref{sub}(a) give smooth connected curves. Theorem~\ref{sub}(b) permits sums with multiplicities and does not establish a single-particle interpretation. Even for a smooth curve we do not compute the cohomology governing the quantum BPS states or prove nonvanishing of a Gopakumar--Vafa invariant.

For example, some Calabi--Yau threefolds with $h^1(\OO_X)=0$ are quotients of abelian threefolds by free finite group actions \cite{os}. Every map from $\mathbb P^1$ lifts to the abelian cover and is constant. Hence their genus-zero invariants vanish in every nonzero class. Theorem~\ref{tower} still gives smooth curves in every interior direction. Any genus-zero positivity statement for movable classes, as discussed in \cite{vwx}, would have to exclude such quotients.

\paragraph{The boundary.} If $q$ lies on the boundary of $\cC$, the black-hole argument does not apply directly, since the horizon either has zero area or sits where a divisor shrinks \cite{f12}. The curve statement on the boundary is related to the open question whether nef classes on Calabi--Yau threefolds are effective.

\paragraph{Checks.} The program \texttt{verify\_f13.py} uses floating-point approximations to locate $L$ and checks the rational products exactly for $3{,}594$ charges in three examples from \cite{ahr,ghmmr}, including charges on a flop wall in dual coordinates. In the example of \cite[App.\ C.2]{ghmmr} the nef generators $D_1=h|_X$ and $D_2=\xi|_X$ have $D_1^2=(0,3)$ and $D_2^2=(7,14)$. For all integral $q=(q_1,q_2)$ with $q_2\ge2q_1\ge0$ the identity
\[
 21q=7(q_2-2q_1)D_1^2+3q_1D_2^2
\]
gives a nonnegative integral combination on the whole dual cone of that example. This arithmetic identity is independent of the geometric index-one construction above.

\paragraph{Prior work.} Lehmann and Xiao \cite{lx} showed that rays of irreducible movable curves are dense in $\cC$. Wu \cite{wu} proved the same for smooth curves with ample normal bundle on any smooth projective variety, and obtained every rational interior ray for certain blowups. For Calabi--Yau threefolds the asymptotic weak gravity conjecture was established in weak-coupling limits by Fierro Cota, Mininno, Weigand and Wiesner \cite{cmww}. The initial literature search on 27 December 2026 found no earlier statement of the interior tower theorem for Calabi--Yau threefolds. It was not exhaustive.

\paragraph{Provenance.} Claude (Anthropic) selected the problem, developed the original argument and program, wrote the first draft and searched the literature. ChatGPT (OpenAI) suggested the integral homology argument and the strengthening of Theorem~\ref{sub}(a) to smooth connected curves in an \href{https://github.com/long-mathematics/swampland-conjectures/issues/38\#issuecomment-8124072334}{independent AI review}. This version combines Claude's \href{https://github.com/long-mathematics/swampland-conjectures/pull/42}{parallel revision} with ChatGPT's expanded proofs and index-one example. The geometric inputs from \cite{f12} are Theorem~1 and Proposition~2, unaffected by the correction to its Theorem~3(b). No independent human verification is claimed.

ChatGPT (OpenAI) checked the references and revised the estimates for this version.

\end{document}